\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[letterpaper,hmargin=1.14in,top=1.05in,bottom=1.05in,headheight=14pt,headsep=18pt,footskip=27pt]{geometry}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks,allcolors=MidnightBlue]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\ddc}{dd^{c}}
\newcommand{\ii}{\mathrm i}
\newcommand{\bpa}{\bar\partial}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\newcommand{\BC}{\mathrm{BC}}
\newcommand{\reg}{\mathrm{reg}}
\newcommand{\sing}{\mathrm{sing}}
\newcommand{\OM}{\mathcal M}
\newcommand{\OY}{\mathcal Y}
\newcommand{\FF}{\mathcal F}
\newcommand{\loc}{\mathrm{loc}}

\newcommand{\eps}{\varepsilon}

\DeclareMathOperator{\Ric}{Ric}
\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\Rea}{Re}

\numberwithin{equation}{section}

\usepackage{needspace}
\renewcommand{\eps}{\epsilon}

\theoremstyle{definition}
\newtheorem{setup}{Setup}[section]
\newtheorem{defn}[setup]{Definition}
\newtheorem{notation}[setup]{Notation}
\newtheorem{construction}[setup]{Construction}

\title[The singular Gauduchon problem]{Prescribing the Chern--Ricci form\\
in a singular Gauduchon class}
\author{Yau Tian}
\date{}
\hypersetup{pdftitle={Prescribing the Chern-Ricci form in a singular Gauduchon class},
  pdfauthor={Yau Tian}}
\begin{document}
\raggedbottom
\begin{abstract}
We prove that Kawamata log terminal singularities characterize
solvability of the Calabi--Yau type problem for Gauduchon metrics
on compact normal \(\QQ\)-Gorenstein complex spaces of dimension
at least three.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:statement}

For a Gauduchon metric \(\beta\) on a compact complex manifold of
dimension \(n\), the form \(\beta^{n-1}\) determines an Aeppli class.
The theorem of Székelyhidi, Tosatti and Weinkove
\cite[Theorem~1.3]{STW} allows one to prescribe the Chern--Ricci
form in the first Bott--Chern class while keeping this Aeppli class
fixed. On a singular space both requirements concern the metric on
the regular locus, but the class to be fixed lives on the whole space.

Cerqueira-Gonçalves posed this problem for smoothable spaces with
isolated singularities in dimension at least three
\cite[Problem CYG and Setting (SF), pp.~2, 4, 8]{CG}.
When the singular set contains a compact curve, adding the current
of integration over the curve can change the class of an extension
without changing the metric anywhere on the regular locus.
We specify the extension by integration over that locus.
With this convention the answer is governed by the discrepancies
of the space, whatever the dimension of its singular set.

\subsection{The prescribed class}
Defining the class requires a mass bound near the singular set.

\begin{setup}\label{setup:space}
Let \(X\) be a connected compact normal complex space of dimension
\(n\geq 3\). Assume that \(mK_X\) is Cartier for some integer \(m\geq1\).
Write \(X^\circ=X_{\reg}\) and \(\ddc=\ii\partial\bpa\).
A metric on \(X^\circ\) is a smooth positive definite Hermitian form.
Test forms on \(X\) are local restrictions of smooth ambient forms.
Fix a Hermitian form \(\omega\) on \(X\) locally induced by a smooth
ambient Hermitian metric.
\end{setup}

\begin{defn}[Finite mass]\label{defn:mass}
For a metric \(\beta\) with \(\ddc\beta^{n-1}=0\), the condition
\begin{equation}\label{eq:mass}
 \int_{X^\circ}\beta^{n-1}\wedge\omega<\infty
\end{equation}
means that its Gauduchon form \(\beta^{n-1}\) has \emph{finite mass}.
We write \(\widetilde{\beta^{n-1}}\) for the current obtained by
integrating over \(X^\circ\) against tests on \(X\). More generally,
a tilde denotes trivial extension whenever the form has locally
finite mass.
\end{defn}

Compactness makes any two choices of \(\omega\) uniformly comparable.
For the positive form \(\beta^{n-1}\), condition \eqref{eq:mass}
is precisely what is needed for integration to define a current.
In fact, testing any positive current extension against \(\omega\)
already gives \eqref{eq:mass}.

\Needspace{4\baselineskip}
Bounded Gauduchon metrics, such as
those in \cite[Theorem~3.7]{Pan}, satisfy this condition.
Remark~\ref{rem:finite} explains why it is automatic for isolated
singularities and gives a counterexample along a singular curve.

\begin{notation}[Aeppli classes]\label{not:aeppli}
For real currents of bidegree \((n-1,n-1)\) we write \([T]_A\)
for the class of a \(\ddc\)-closed current \(T\) in
\[
 H_A^{n-1,n-1}(X,\RR)
 =\frac{\{T\mid\ddc T=0\}}
 {\{\partial U+\bpa\overline U\mid
                U\text{ a current of bidegree }(n-2,n-1)\}} .
\]
\end{notation}

We put \(\Ric(\alpha)=\Ric(\alpha^n)\), with
\(\Ric(f\,dV_{\rm eucl})=-\ddc\log f\) in holomorphic coordinates.
A smooth representative of \(c_1^{\BC}(X)\) is the curvature of
a smooth metric on \(-mK_X\) divided by \(m\), in this normalization.
The next theorem retains all three requirements of Problem CYG.
It imposes no smoothability assumption and leaves the volume scale free.

\begin{theorem}[The singular Gauduchon problem]\label{thm:main}
Suppose the metric \(\beta\) on \(X^\circ\) satisfies
\(\ddc\beta^{n-1}=0\) and \eqref{eq:mass}. Let \(\eta\) be a smooth real
representative of \(c_1^{\BC}(X)\). Then \(\widetilde{\beta^{n-1}}\)
is \(\ddc\)-closed. There exists a metric \(\alpha\) on \(X^\circ\)
with \(\int_{X^\circ}\alpha^{n-1}\wedge\omega<\infty\) and
\begin{equation}\label{eq:goal}
 \ddc\widetilde{\alpha^{n-1}}=0,\qquad
 [\widetilde{\alpha^{n-1}}]_A=[\widetilde{\beta^{n-1}}]_A,\qquad
 \Ric(\alpha)=\eta|_{X^\circ}
\end{equation}
if and only if \(X\) has Kawamata log terminal \textup{(klt)} singularities.
In the klt case one can take \(\alpha^n=c\mu_h\) for a constant \(c>0\)
and the adapted volume specified below.
\end{theorem}

To describe the adapted volume, let \(h\) be the dual metric on
\(mK_X\). In a local frame \(\sigma\) put
\[
 \mu_h=\left(\frac{\ii^{mn^2}\sigma\wedge\bar\sigma}{|\sigma|_h^2}\right)^{1/m}
 \quad\text{on }X^\circ .
\]
The numerator is a pluricanonical density. A change of frame
multiplies numerator and denominator by the same factor.
Changing the metric realizes any smooth \(\ddc\)-change of its
curvature representative, so we choose \(h\) with
\(\Ric(\mu_h)=\eta|_{X^\circ}\).
The problem is now to realize a constant multiple of \(\mu_h\)
as the volume of a metric in the prescribed class.

\subsection{Outline of the proof}
The Aeppli constraint determines how we introduce a potential.
Guedj and Lu \cite[Theorem~4.5]{GL} prescribe the Ricci form on
a klt space by adding \(\ddc\varphi\) to a Hermitian form.
For a general Gauduchon metric, applying \(\ddc\) to the
\((n-1)\)-st power of this perturbation leaves terms containing
\(\ddc\beta^j\) for \(j<n-1\).
We use the potential of \cite[(4.1)--(4.3)]{STW}, which changes
\(\beta^{n-1}\) within its Aeppli class. To use it on a compact
orbifold we first need a smooth positive lift of that class.

Consider a resolution \(\pi\colon Y\to X\). Correcting the lift by a power
of an exceptional curvature form can change its class downstairs
when the divisor has positive-dimensional image. In Section~\ref{sec:lift}
we construct currents on individual fibres. They push forward to
zero, but their pairings with the exceptional divisors form an
invertible matrix. In Section~\ref{sec:roots} we vary the lifted
class in these directions to obtain a positive representative on
an orbifold over \(Y\).

The orbifold charts remove the poles of the adapted volume.
The resulting smooth density may still vanish.
Sections~\ref{sec:analytic}--\ref{sec:limit} establish estimates
independent of the positive lower bound in an approximation of
this density. We then descend the solution in Section~\ref{sec:descent}.

For the converse, the prescribed curvature only tells us at first
that the logarithm of the volume ratio is pluriharmonic on \(X^\circ\).
The pairing matrix rules out divisorial terms in its complex Hessian
on \(Y\). Once the ratio is constant, a weighted mass estimate from
Section~\ref{sec:lift} excludes even a discrepancy equal to \(-1\).

\section{Preliminaries on the resolution}\label{sec:lift}

Two features of the resolution will enter both directions of
Theorem~\ref{thm:main}. A logarithmic potential controls mass near
the exceptional set. Its curvature also gives a family of currents
dual, up to an invertible matrix, to the exceptional divisors.

\begin{notation}[Positive roots]\label{not:power}
We call a smooth real \((n-1,n-1)\)-form strictly positive if its
matrix on \(\bigwedge^{n-1}T^{1,0}\) is positive definite.
Every such form has a unique positive \((n-1)\)-st root.
In a unitary frame the normalized Hodge star sends the
\((n-1)\)-st power of a metric with matrix \(A\) to
\((\det A)A^{-1}\). Its determinant determines \(\det A\), and
inverting the matrix then recovers \(A\) smoothly.
\end{notation}

\begin{setup}[The exceptional divisor]\label{setup:resolution}
Choose a log resolution \(\pi\colon Y\to X\) by successive blow-ups
with smooth centres over \(X_{\sing}\), isomorphic over \(X^\circ\).
Write \(E=\pi^{-1}(X_{\sing})_{\rm red}=\bigcup_{i=1}^l E_i\)
for the divisor with simple normal crossings.
Bierstone and Milman \cite[Theorem~1.1, the preceding paragraph and
condition \textup{(2\('\))}]{BM} give such a sequence for complex
analytic spaces, finite over a compact space. For smooth \(X\)
we take the identity and omit all exceptional terms.
\end{setup}

\subsection{A metric in the fibre directions}
The pullback \(\pi^*\omega\) vanishes on \(\ker d\pi\). We supply the
missing positivity with the curvature of an exceptional line bundle.

\begin{construction}[Relative positivity]\label{con:relative}
We seek an effective divisor \(D=\sum_i b_i E_i\) with all \(b_i>0\)
and a metric on \(\mathcal O(-D)\) whose curvature \(\Theta\) is
strictly positive on nonzero vectors in \(\ker d\pi\).
Compactness then gives a Hermitian form
\begin{equation}\label{eq:relative}
 \tau=\Theta+A\pi^*\omega
\end{equation}
for \(A>0\) sufficiently large. See also \cite[pp.~14--15]{Pan}.

Let \(X_0=X,\ X_N=Y\), and denote by \(h_j\colon Y\to X_j\)
the map to the \(j\)-th space in the sequence. We compare all
curvatures on the smooth manifold \(Y\), taking differentials of
the \(h_j\) in local embeddings of their targets.
At the \(j\)-th blow-up the ideal of the centre becomes
\(\mathcal O(-D_j)\). Its local generators embed \(X_j\) in the
product of an open subset of \(X_{j-1}\) with projective space.
Under this embedding \(\mathcal O(-D_j)\) comes from \(\mathcal O(1)\).

Pull the local Fubini--Study metrics back to \(Y\). Glue their
weights using a partition of unity pulled back from \(X_{j-1}\),
and write \(\theta_j\) for the curvature.
On \(\ker dh_{j-1}\) the first derivatives and complex Hessians of
the partition functions contribute zero. The projective
coordinates detect exactly the directions in this kernel that
survive under \(dh_j\). Thus \(\theta_j\) is nonnegative on
\(\ker dh_{j-1}\), with null space \(\ker dh_j\) there.

Choose positive integers \(c_j\) in descending order from \(N\) to
\(1\). At stage \(j\), the sum \(\sum_{k>j}c_k\theta_k\) is already
positive on the unit vectors of \(\ker dh_j\). This condition is
vacuous at \(j=N\) since \(h_N\) is the identity. On the compact
set of unit vectors in \(\ker dh_{j-1}\) outside a neighbourhood of
those vectors, \(\theta_j\) has a positive lower bound.
A sufficiently large \(c_j\) therefore makes
\(\sum_{k\ge j}c_k\theta_k\) positive on all nonzero vectors of
\(\ker dh_{j-1}\).

Since \(h_0=\pi\), the tensor product metric for
\(D=\sum_j c_jh_j^*D_j\) has the required curvature.
The inverse images of the centres cover \(E\) and lie over
\(X_{\sing}\), so each \(b_i\) is positive.
\end{construction}

With the dual metric on \(\mathcal O(D)\) let \(H=\log|s_D|^2\),
where \(s_D\) is the canonical section. Shift \(H\) by a constant
so that \(H<-1\). Then \(\ddc H=\Theta\) off \(E\). Relabelling
the components through a point and writing their local equations
as \(s_i=0\), we have
\begin{equation}\label{eq:log}
 H=\sum_{i=1}^r b_i\log|s_i|^2+g,\qquad g\text{ smooth}.
\end{equation}
On all of \(Y\) the current identity is
\(\ddc H=\Theta+2\pi\sum_i b_i[E_i]\).
Wedging with \(\Theta^{n-2}\) and pushing forward gives terms
\(\pi_*([E_i]\wedge\Theta^{n-2})\). If \(\pi(E_i)\) has positive
dimension, a test \((1,1)\)-form can have nonzero pullback to
\(E_i\). This is the reason to work with individual fibres below.

\subsection{Extension across the exceptional divisor}
The next estimate upgrades the bound measured by \(\pi^*\omega\)
to a bound measured by \(\tau\). The extra term in the estimate
will detect the borderline discrepancy in Section~\ref{sec:descent}.

\begin{lemma}[Mass and closedness on the resolution]\label{lem:extend}
Let \(R\) be a smooth positive \(\ddc\)-closed form of bidimension
\((1,1)\) on \(Y\setminus E\), and suppose
\(M=\int_{Y\setminus E}R\wedge\pi^*\omega<\infty\).
Then \(R\) has finite mass on \(Y\), and its trivial extension is
\(\ddc\)-closed. Moreover, with \(v=H-\log(-H)\) we have
\begin{equation}\label{eq:cusp}
 B:=\ddc v+2A\pi^*\omega\ge\tau,\qquad
 \int_{Y\setminus E}R\wedge B<\infty .
\end{equation}
\end{lemma}
\begin{proof}
We use two truncations of the logarithmic potential. The first
controls the derivatives of cutoffs, while the second gives the
weighted integral in \eqref{eq:cusp}.

\smallskip
\noindent\textbf{Step 1.} We bound the mass for both weights.
Set \(B_H=\ddc H+A\pi^*\omega=\tau\) and \(B_v=B\).
Since \(1<1-H^{-1}<2\), differentiation gives
\[
 B_v=(1-H^{-1})\Theta+2A\pi^*\omega
                 +H^{-2}\ii\partial H\wedge\bpa H
 \ \ge\ \tau+H^{-2}\ii\partial H\wedge\bpa H .
\]
Let \(\chi\) be smooth, nondecreasing and convex, zero on
\((-\infty,0]\), with \(\chi'=1\) on \([1,\infty)\) and
\(\chi''>0\) on \((0,1)\).
For \(w=H\) or \(v\), the function \(\chi(w+t)\) has compact
support in \(Y\setminus E\). Testing \(\ddc R=0\) against it gives
\begin{equation}\label{eq:shell}
 \int_{Y\setminus E}R\wedge
 \left(\chi'(w+t)B_w+\chi''(w+t)\ii\partial w\wedge\bpa w\right)
 \le 2A M .
\end{equation}
The left side equals the integral of \(R\wedge\pi^*\omega\) with
weight \(A\chi'(w+t)\) for \(H\) and \(2A\chi'(w+t)\) for \(v\).
Both summands on the left are nonnegative.
Since \(\chi'(w+t)\to1\), Fatou's lemma gives the two mass bounds
as \(t\to\infty\).

\smallskip
\noindent\textbf{Step 2.} We show that no boundary term remains
in the equation for \(R\).
The minimum of \(\chi''\) on \([1/4,3/4]\) is positive. For \(w=H\),
the second term in \eqref{eq:shell} thus controls the integral of
\(R\wedge\ii\partial H\wedge\bpa H\) on \(1/4<H+t<3/4\) uniformly
for large \(t\). Covering a band of width \(j\) by \(O(j)\) of
these bands gives
\[
 \int_{\{-2j<H<-j\}} R\wedge\ii\partial H\wedge\bpa H\le Cj .
\]
Choose a smooth cutoff \(0\le\rho\le1\) equal to zero on
\((-\infty,-2]\) and to one on \([-1,\infty)\).
For \(\zeta_j=\rho(H/j)\) the terms quadratic in \(dH\) carry a
factor \(j^{-2}\). The term containing \(\ddc H=\Theta\) carries
a factor \(j^{-1}\) and is controlled by the finite \(\tau\)-mass.
Hence
\[
 \int_{Y\setminus E}|R\wedge\ddc\zeta_j|
 +\int_{Y\setminus E} R\wedge\ii\partial\zeta_j\wedge\bpa\zeta_j
 \le C/j .
\]
For a smooth function \(\phi\) on \(Y\), expand
\(\int R\wedge\ddc(\zeta_j\phi)=0\). The first integral above, multiplied by
\(\|\phi\|_\infty\), bounds the term containing \(\ddc\zeta_j\). The second, together with Cauchy--Schwarz for
\(R\), makes both mixed terms tend to zero. Dominated convergence
in the remaining term yields
\(\int_{Y\setminus E}R\wedge\ddc\phi=0\).
\end{proof}

Apply Lemma~\ref{lem:extend} to \(R=(\pi^*\beta)^{n-1}\).
Here \(M\) is exactly the integral in \eqref{eq:mass}.
Denote the trivial extension of \(R\) to \(Y\) by \(T\).
Change of variables gives \(\pi_*T=\widetilde{\beta^{n-1}}\).
Since pushforward commutes with \(\ddc\), this proves the extension
assertion in Theorem~\ref{thm:main}.

\begin{remark}[The role of finite mass]\label{rem:finite}
For isolated singularities the finite mass in \eqref{eq:mass} is
automatic. Add to \(H\) the pullback of a smooth function on \(X\)
equal to a sufficiently large multiple of the ambient squared radius
near each singular point. Its new complex Hessian is positive definite
near \(E\) by \eqref{eq:relative}. Testing with the same \(\chi\) and
the new \(H\), the integral on this neighborhood is bounded by that
on the compact complement, where the test Hessians are fixed for
large \(t\). Fatou's lemma gives finite mass on \(Y\), hence on \(X\).

For comparison let \(Z\) be a projective quadric cone surface with
vertex \(o\), and \(X=Z\times\mathbb P^1\). The local surface equation
\(xy=z^2\) is resolved by one blow-up at \(o\), of discrepancy zero
by adjunction (the ambient discrepancy and the multiplicity are both
two). Thus \(X\) is klt with singular locus a curve. Let \(\omega\)
be a product Kähler form and \(p:X\to Z\) the projection. Take a
smooth positive volume form \(\nu\) of infinite mass on
\(Z\setminus\{o\}\), for instance by adding nonnegative unit-mass
bumps in disjoint annuli tending to \(o\) to a smooth positive volume.
On \(X^\circ\) the form \(\omega^2+p^*\nu\) is strictly positive and
closed, hence the square of a Gauduchon metric. Its integral against
\(\omega\) is infinite. This metric has no Gauduchon class defined
by trivial extension.

Even for the bounded input \(\beta=\omega\) on this example, adding
\([\{o\}\times\mathbb P^1]\) to the trivial extension of \(\omega^2\)
changes its Aeppli class. Pairing with a pulled-back Kähler form
from the second factor detects the change.
\end{remark}

\subsection{Pairing with the exceptional divisors}
A current of bidimension \((1,1)\) carried by a single fibre can
pair nontrivially with the exceptional classes even though its
pushforward vanishes. Let \(\xi_i\) be the curvature of a smooth
metric on \(\mathcal O(E_i)\) divided by \(2\pi\).
Then \([E_i]-\xi_i\) is \(\ddc\)-exact as a current.

\begin{lemma}[Pairing fibre currents with exceptional divisors]\label{lem:fibres}
There exist positive closed currents \(P_i\) of bidimension \((1,1)\)
on \(Y\), each supported in a single fibre of \(\pi\), with
\(\pi_*P_i=0\), such that the real matrix
\[
 M_{ij}=\int_Y P_i\wedge\xi_j,\qquad 1\le i,j\le l ,
\]
is invertible.
\end{lemma}
\begin{proof}
Put \(Z_i=\pi(E_i)\). Normality of \(X\) implies
\(\dim Z_i\le n-2\). We choose a smooth connected component
\(F_i\) of a fibre of \(E_i\to Z_i\) meeting
\(E_i\setminus\bigcup_{j\ne i}E_j\).
Over the smooth locus of \(Z_i\) the maximal-rank locus meets
this open subset of \(E_i\). Its image contains an open set, in
which Sard's theorem gives a regular value. Take the component
of that fibre meeting the chosen subset. This also covers the case
in which \(Z_i\) is a point. We obtain \(r_i=\dim F_i=n-1-\dim Z_i\ge1\).

The form \(\Theta|_{F_i}\) is Kähler by
Construction~\ref{con:relative}. Set
\begin{equation}\label{eq:vertical}
 P_i=[F_i]\wedge\Theta^{r_i-1}.
\end{equation}
This current is positive and closed. Every \((1,1)\)-test form
from \(X\) pulls back to zero on \(F_i\), so \(\pi_*P_i=0\).

For \(j\ne i\) the canonical section of \(\mathcal O(E_j)\) is
not identically zero on \(F_i\). Poincaré--Lelong and Stokes
identify \(M_{ij}\) with the integral of \(\Theta^{r_i-1}\)
over the divisor of its zeros. Thus the off-diagonal entries
are nonnegative. Since \(\Theta\) represents
\(-2\pi\sum_j b_j[\xi_j]\), the weighted row sums satisfy
\begin{equation}\label{eq:matrix}
 \sum_j M_{ij} b_j=-\frac1{2\pi}\int_{F_i}\Theta^{r_i}<0 .
\end{equation}
It follows that \(M\operatorname{diag}(b_j)\) has negative diagonal
and is strictly diagonally dominant by rows. Therefore \(M\) is
invertible.
\end{proof}

\Needspace{7\baselineskip}
The next lemma will control the volume ratio in the converse.

\begin{lemma}[Currents on the exceptional divisor]\label{lem:exceptional}
A real \(d\)-closed \((1,1)\)-current of order zero supported on \(E\)
is a real linear combination of the \([E_i]\). If it is
\(\ddc\)-exact on \(Y\), it is zero.
\end{lemma}
\begin{proof}
Let \(S\) be such a current. Near a point where \(E=\{s=0\}\)
is smooth, the order-zero hypothesis gives \(sS=\bar sS=0\).
Differentiating and using closedness gives
\(ds\wedge S=d\bar s\wedge S=0\). Only the normal coefficient
can remain. Its tangential derivatives vanish by closedness, so
\(S\) is locally a constant multiple of integration over the divisor.
The complement of the other components in each \(E_i\) is connected.
Subtracting these multiples of \([E_i]\) leaves a current
supported on the crossings.

On the open strata of codimension two the two independent
holomorphic normal differentials both wedge to zero with the
remaining current. In bidegree \((1,1)\) this forces the current
to vanish. Proceeding in order of increasing codimension removes
all the remaining strata.

Suppose now that \(\sum_j t_j[E_j]\) is \(\ddc\)-exact.
Then \(\sum_jt_j\xi_j\) is the complex Hessian of a global
distribution. Tracing with \(\tau\) gives a scalar elliptic equation
with smooth right hand side, so the potential is smooth.
We can therefore integrate its complex Hessian against each closed
\(P_i\). Stokes gives \(Mt=0\), and Lemma~\ref{lem:fibres}
yields \(t=0\).
\end{proof}

\section{Lifting the class to a root orbifold}\label{sec:roots}

The lift must serve two purposes. The adapted volume should become
a smooth density, possibly with zeros. The prescribed class should
admit a strictly positive smooth representative upstairs. We choose
the orbifold to meet the first requirement and then prove positivity
by separation on that orbifold.

\subsection{The adapted volume in root coordinates}
Write the discrepancy formula on the resolution of
Setup~\ref{setup:resolution} as
\[
 K_Y=\pi^*K_X+\sum_i a_i E_i,\qquad a_i\in\QQ .
\]
The condition that \(X\) be klt means that \(a_i>-1\) for every
\(i\). In a polydisc meeting \(r\) components the pullback of a
local generator of \(mK_X\) has orders \(ma_i\) in a frame of
\(mK_Y\). Thus
\begin{equation}\label{eq:density}
 \pi^*\mu_h=e^G\prod_{i=1}^r |s_i|^{2a_i}\,dV_s ,
\end{equation}
where \(s_i=0\) defines \(E_i\), \(dV_s\) denotes coordinate volume
and \(G\) is smooth. For klt singularities this gives local
integrability of the volume, as in \cite[Lemma~6.4]{EGZ}.
We will also use \eqref{eq:density} in the converse, before we
know the signs of \(a_i+1\).

\begin{construction}[The root orbifold]\label{con:roots}
Assume for the remainder of this section that \(X\) is klt.
Choose integers \(m_i\ge2\) such that
\[
 k_i=m_i(a_i+1)-1\in\mathbb Z_{\ge0}.
\]
For instance, \(ma_i\) is integral and \(m(a_i+1)>0\), so the choice
\(m_i=2m\) works simultaneously for all components.
Give \(Y\) the orbifold structure \(q\colon\OY\to Y\) with chart maps
\[
 s_i=w_i^{m_i}\ (1\le i\le r),\qquad s_i=w_i\ (i>r).
\]
The product of the groups of \(m_i\)-th roots of unity acts in the
first \(r\) coordinates. On an overlap the defining equations of
a fixed component differ by a holomorphic unit. Taking a local root
of the unit gives the change of coordinates, unique up to the
group action. If a component misses a smaller chart, we use a
local inverse away from its branch locus. These charts define
an orbifold with underlying space \(Y\) without requiring a global
branched cover.
\end{construction}

Functions and forms on \(\OY\) are compatible smooth invariant
objects in the charts. We integrate using a partition of unity and
divide each chart integral by the group order. This gives Stokes'
formula and \(q_*q^*=\mathrm{id}\) on smooth forms viewed as currents.
Put \(\Pi=\pi\circ q\) and \(\mathcal E=q^{-1}(E)\).
Then \(\Pi\) identifies \(\OY\setminus\mathcal E\) with \(X^\circ\).
The complex Jacobian contributes \(m_i-1\) to the order \(m_ia_i\)
in each branched coordinate. Consequently
\begin{equation}\label{eq:roots}
 \Pi^*\mu_h=e^{G'}\prod_{i=1}^r |w_i|^{2k_i}\,dV_w
\end{equation}
with \(G'\) smooth. The expressions on the right define a global
smooth nonnegative density on \(\OY\).

\subsection{Pairings on the resolution}
The current \(T\) from Section~\ref{sec:lift} can be singular along
\(E\). In the separation argument we need a lower bound for the
pairing of its class with a positive closed current \(S\).
The next lemma uses the product of the two currents only off \(E\).

\begin{lemma}[A lower bound for the pairing]\label{lem:pair}
Suppose \(R\) is a positive \(\ddc\)-closed current of bidimension
\((1,1)\), smooth off \(E\) and giving no mass to \(E\).
Let \(S=\xi+\ddc p\) be a positive closed \((1,1)\)-current, where
\(\xi\) is a smooth closed real form and \(p\) is quasi-plurisubharmonic.
Then
\begin{equation}\label{eq:pair}
 \int_Y R\wedge\xi\ \ge\ \int_{Y\setminus E} R\wedge S .
\end{equation}
\end{lemma}
\begin{proof}
The function \(H\) of \eqref{eq:log} tends to \(-\infty\) at \(E\).
Set \(p_j=\max\{p+j^{-1}H,-j\}\) and \(S_j=\xi+\ddc p_j\).
Since \(p\) is bounded above, \(p_j=-j\) on a neighbourhood of \(E\)
that may shrink with \(j\).

There is a uniform lower bound \(S_j\ge-C\tau\). In fact,
\eqref{eq:log} and \(S\ge0\) give a common lower Hessian bound
for \(p+j^{-1}H\). In each small coordinate ball, adding a fixed
multiple of \(|z|^2\) to both branches makes them plurisubharmonic.
Their maximum then has the same lower bound after subtracting
this multiple. Off \(E\), the truncations converge to \(p\) in
\(L^1_{\loc}\).

The product \(R\wedge S_j\) is defined on all of \(Y\) since \(S_j\)
is smooth near \(E\) and \(R\) is smooth elsewhere. Off \(E\),
\(p_j+j\) is a compactly supported distribution. Integration by parts
against \(R\) gives \(\int_YR\wedge S_j=\int_YR\wedge\xi\).
On \(Y\setminus E\) the positive measures \(R\wedge(S_j+C\tau)\)
converge in distributions to \(R\wedge(S+C\tau)\).
Apply lower semicontinuity of mass on this open set.
Since \(R\) gives no mass to \(E\), the correction
\(C\int_YR\wedge\tau\) cancels from the two sides, giving
\eqref{eq:pair}.
\end{proof}

We also need smooth representatives before taking pullbacks by \(q\).
At this stage we impose no positivity on the representatives.

\begin{lemma}[Smooth representatives of Aeppli classes]\label{lem:smooth}
Every real \(\ddc\)-closed \((n-1,n-1)\)-current \(R\) on \(Y\) admits a
smooth real representative \(R_0\) in its Aeppli class.
\end{lemma}
\begin{proof}
Let \(\mathcal D(U,W)=\partial U+\bpa W\) be the operator into
bidegree \((n-1,n-1)\) and \(Q=\ddc\) the operator out of it.
Form the adjoints with respect to a fixed smooth metric. The operator
\[
 L=(\mathcal D\mathcal D^*)^2+Q^*Q
\]
is elliptic. To see this, take a nonzero real covector. The kernel
of exterior multiplication by the product of its \((1,0)\) and
\((0,1)\) parts is the sum of the images of exterior multiplication
by the two parts separately. This proves exactness of the symbol
sequence in the middle degree and hence ellipticity of \(L\).

Elliptic decomposition gives \(R=R_0+Lw\) with \(R_0\) smooth in
\(\ker L\) and \(w\) a distribution. We have \(QR_0=QR=0\) and
\(Q\mathcal D=0\), so \(QQ^*(Qw)=0\). The symbol of \(Q\) maps
onto top degree. Thus \(QQ^*\) is elliptic there and \(Qw\) is
smooth. Pairing its equation with \(Qw\) gives \(Q^*Qw=0\).
It follows that \(R-R_0\) belongs to the image of \(\mathcal D\)
on currents. Taking real parts gives the required decomposition.
\end{proof}

\subsection{Separation after varying the class along fibres}
The freedom to add the classes of the currents \(P_i\) will
exclude separating currents supported on the exceptional divisor.
For a separating current with mass off \(E\), strict positivity
there will suffice.

\begin{proposition}[A positive lift of the Gauduchon class]\label{lem:rootlift}
There is a smooth Gauduchon metric \(\gamma\) on \(\OY\) with
\(\big[\Pi_*\gamma^{n-1}\big]_A=[\widetilde{\beta^{n-1}}]_A\).
\end{proposition}
\begin{proof}
Use Lemma~\ref{lem:smooth} to choose smooth real \(\ddc\)-closed
representatives \(T_0,\Phi_i\) of the Aeppli classes of \(T,P_i\)
on \(Y\). Consider the affine space
\begin{equation}\label{eq:affine}
 \mathcal A=q^*T_0+\sum_{i=1}^l\RR\, q^*\Phi_i
 +\{\partial U+\bpa\overline U\mid
       U\in C^\infty_{n-2,n-1}(\OY)\}.
\end{equation}
Only smooth forms are pulled back by \(q\).
Every element of \(\mathcal A\) is \(\ddc\)-closed. Its pushforward
has the prescribed class because \(q_*q^*=\mathrm{id}\) on smooth
forms, \(\pi_*P_i=0\), and pushforward commutes with \(\partial\)
and \(\bpa\).

\smallskip
\noindent\textbf{Step 1.} We obtain the constraints on a separating
current downstairs. Suppose that \(\mathcal A\) contains no strictly
positive form. The strictly positive smooth \((n-1,n-1)\)-forms
constitute an open convex cone, nonempty by partitions of unity.
Separate this cone from \(\mathcal A\) by Hahn--Banach.
Scaling in the cone makes the separating functional nonnegative
on the cone and nonpositive on \(\mathcal A\).
It therefore annihilates every direction of \(\mathcal A\).

The functional defines a nonzero positive \((1,1)\)-current \(S\).
Testing the last summand of \eqref{eq:affine} with \(U\) and
\(\ii U\) gives \(dS=0\). Averaging local tests over the finite
group gives these assertions in each chart.
The positive closed current \(S'=q_*S\) is nonzero.
This follows from the isomorphism away from the branch divisor
if \(S\) has mass there. If \(S\) is supported on the branch
divisor, the local argument in Lemma~\ref{lem:exceptional}
expresses it in each chart as a positive sum of divisor currents.
At a generic point over \(E_i\) the stabilizer has order \(m_i\),
so integration over the corresponding orbifold divisor pushes
forward to \(m_i^{-1}[E_i]\). Thus \(S'\ne0\) in this case as well.
The separation inequalities now read
\begin{equation}\label{eq:separator}
 \int_Y T_0\wedge S'\le0,\qquad
 \int_Y\Phi_i\wedge S'=0\quad(1\le i\le l).
\end{equation}

\smallskip
\noindent\textbf{Step 2.} We exclude support on \(E\).
If \(S'\) is supported on \(E\), Lemma~\ref{lem:exceptional} gives
\(S'=\sum_jt_j[E_j]\). Since \(\Phi_i\) is smooth and
\(\ddc\)-closed and \(\xi_j\) is smooth and closed, we have
\[
 \int_Y\Phi_i\wedge[E_j]
 =\int_Y\Phi_i\wedge\xi_j
 =\int_Y P_i\wedge\xi_j=M_{ij}.
\]
The equalities in \eqref{eq:separator} imply \(Mt=0\).
Lemma~\ref{lem:fibres} gives \(t=0\), contradicting \(S'\ne0\).

\smallskip
\noindent\textbf{Step 3.} We exclude mass off \(E\).
Suppose that \(S'|_{Y\setminus E}\ne0\).
Write \(S'=\xi+\ddc p\) as in Lemma~\ref{lem:pair}.
For this decomposition, patch local plurisubharmonic potentials
with a partition of unity. Their differences on overlaps are
smooth pluriharmonic functions. The patched potential is therefore
locally a potential plus a smooth function.

Use the \(\ddc\)-closedness of \(T_0\) and the closedness of \(\xi\)
to change representatives in turn. By \eqref{eq:separator} and
Lemma~\ref{lem:pair},
\[
 0\ge\int_Y T_0\wedge S'=\int_Y T_0\wedge\xi
 =\int_Y T\wedge\xi
 \ge\int_{Y\setminus E} T\wedge S'>0 .
\]
The last inequality follows from strict positivity of \(T\)
on \(Y\setminus E\). This contradiction proves that \(\mathcal A\)
contains a strictly positive form. Its \((n-1)\)-st root gives \(\gamma\).
\end{proof}

\Needspace{5\baselineskip}
Fix \(\gamma\) from Proposition~\ref{lem:rootlift} and put
\(f=\Pi^*\mu_h/\gamma^n\). By \eqref{eq:roots}, \(f\) is smooth
and nonnegative, and is positive off \(\mathcal E\).
Where \(f>0\), the logarithms of the nonvanishing coordinate
factors are pluriharmonic. The smooth factors therefore give a
uniform lower bound \(\ddc\log f\ge-C\gamma\) there.
These are the hypotheses for the analytic problem that follows.

\section{The Gauduchon equation with a vanishing density}\label{sec:analytic}

We isolate the analytic statement needed for the descent.
Its hypotheses concern the density and the background metric,
so we work on an arbitrary compact complex orbifold.

\begin{setup}[The potential]\label{setup:potential}
Let \((\OM,\gamma)\) be a connected compact complex orbifold of
dimension \(n\ge3\) with a smooth Gauduchon metric.
For a real potential \(u\) set
\begin{align}
 \Psi_u
 &=\gamma^{n-1}+\ddc u\wedge\gamma^{n-2}
       +\Rea(\ii\partial u\wedge\bpa\gamma^{n-2}) \notag\\
 &=\gamma^{n-1}+\Rea\bpa(-\ii\partial u\wedge\gamma^{n-2}).
 \label{eq:ansatz}
\end{align}
The second expression shows that the Aeppli class stays fixed.
The identity holds also for distributional \(u\).
\end{setup}

\begin{proposition}[Prescribing a volume density with zeros]\label{prop:deg}
Suppose \(f\ge0\) is smooth, positive on a dense open set, with
\(\ddc\log f\ge-C\gamma\) on \(\{f>0\}\).
There are \(c>0\) and a real function \(u\) on \(\OM\), smooth on
\(\{f>0\}\), with \(u\in C^{1,\alpha}\) for every \(0<\alpha<1\) and
\(\ddc u\in L^\infty\) in orbifold charts, such that
\(\Psi_u\ge0\) as a current and
\begin{equation}\label{eq:deg}
 \Psi_u>0,\qquad
 \big(\Psi_u^{1/(n-1)}\big)^n=c f\,\gamma^n
 \qquad\text{on }\{f>0\}.
\end{equation}
\end{proposition}

For a smooth positive density the corresponding equation on a
manifold is treated in \cite[Theorem~1.4]{STW}.
We need estimates that remain uniform as the minimum of the density
tends to zero. We begin with the volume scale and the oscillation
of \(u\). Section~\ref{sec:hess} estimates the complex Hessian in
terms of the gradient. Section~\ref{sec:limit} bounds the gradient
and completes the proof of Proposition~\ref{prop:deg}.

\subsection{The continuity path}
Identify real \((1,1)\)-forms with Hermitian endomorphisms using
\(\gamma\), with the factor \(\ii\) removed from their coefficients.
Put
\[
 P(A)=\frac{(\tr A)I-A}{n-1},\quad
 U=\gamma^{-1}\ddc u,\quad
 Z(du)=\frac{\gamma^{-1} *_\gamma}{(n-1)!}
             \Rea(\ii\partial u\wedge\bpa\gamma^{n-2}).
\]
The normalized Hodge star preserves the order of positive forms.
By \cite[(4.1)--(4.3)]{STW} we have
\begin{align}
 B[u]&=\frac{\gamma^{-1} *_\gamma}{(n-1)!}\Psi_u
       = I+P(U)+Z(du)=P(A),\label{eq:B}\\
 A&= I+U+W(du),\qquad W=(\tr Z)I-(n-1)Z . \notag
\end{align}
If \(\Psi_u=\omega^{n-1}>0\), the matrix identity in
Notation~\ref{not:power} gives
\(\det B[u]=(\omega^n/\gamma^n)^{n-1}\).
For fixed \(0<\eps\le1\) we therefore solve for the pair \(u,b\)
along the path \(0\le t\le1\) given by
\begin{equation}\label{eq:path}
 \begin{gathered}
 r=1-t+t(f+\eps),\qquad
 F(A)=\log\det P(A)=h,\qquad h=(n-1)(b+\log r),\\
 B[u]>0,\qquad \sup_{\OM}u=0 .
 \end{gathered}
\end{equation}
Here \(c=e^b\) is the volume scale. In the analytic sections \(h\)
denotes the logarithmic right hand side. The factor \(n-1\) in
its definition determines the weight in \eqref{eq:logbounds}.

The path starts at \(u=b=0\) for \(t=0\).
For openness, temporarily normalize \(u\) to have integral zero.
The linearization in \(u\) is a real scalar elliptic operator \(L\)
with drift and no zeroth order term. Ellipticity follows since
\(P\) sends a nonzero nonnegative Hermitian matrix to a nonzero
nonnegative matrix and \(B[u]\) is positive definite.
The strong maximum principle gives \(\ker L=\RR\).
Evaluation at the two extrema shows that the image of \(L\)
contains no nonzero constant.

To compute the index on orbifold Hölder spaces, first consider
\(L-1\colon C^{2,\alpha}\to C^\alpha\).
It is invertible by continuity from a Riemannian Laplacian minus
one, using the maximum principle and the Schauder estimates.
For the starting operator the coercive weak problem and local
elliptic regularity give the inverse. Averaging test functions
over the group in each chart shows that the weak solutions satisfy
the full lifted equation. Estimates on finitely many smaller charts
give the global estimates.

Since \(C^{2,\alpha}\hookrightarrow C^\alpha\) is compact, \(L\)
has index zero. Its image thus has codimension one, and variation
of \(b\) supplies exactly the missing constant direction.
The implicit function theorem gives openness. Adding a constant
to \(u\) restores the supremum normalization.

\subsection{Bounds for the volume scale and the potential}
All constants in the estimates below are independent of \(t\)
and \(\eps\). At a minimum of \(u\) the gradient vanishes and
\(B[u]\ge I\), which gives \(c\ge1/\sup r\).
For the opposite bound, integrate the trace of \(B[u]\) to obtain
\begin{equation}\label{eq:trace}
 \int_{\OM}\gamma^n
 =\int_{\OM}\Psi_u\wedge\gamma
 =\int_{\OM}\frac{\tr B[u]}{n}\gamma^n
 \ge c^{(n-1)/n}\int_{\OM}r^{(n-1)/n}\gamma^n .
\end{equation}
The first equality follows by integration by parts in
\eqref{eq:ansatz}, using \(\ddc\gamma^{n-1}=0\) and
\(\bpa\gamma^{n-2}\wedge\gamma
=\frac{n-2}{n-1}\bpa\gamma^{n-1}\).
The inequality is the arithmetic--geometric mean inequality for
the eigenvalues of \(B[u]\). Choose a fixed open set on which
\(f\) has a positive lower bound. The same holds for \(r\) there,
so \(0<c_0\le c\le C_0\).

Next, \(\tr B[u]>0\) gives
\(L_0u:=\tr U+\tr Z(du)\ge-n\) for a fixed elliptic operator
with drift. We claim that \(\int_{\OM}|u|^p\gamma^n\le C\)
for some \(p>0\). On each of finitely many smaller chart balls
the weak Harnack inequality bounds the \(L^p\) norm of \(-u\ge0\)
by \(C(1+\inf(-u))\). Start with a ball containing a zero of \(u\).
A bound on one ball controls the infimum on any overlapping ball
by integration over the intersection, which has positive volume.
Connectedness then gives the claim. The finite group orders enter
only in the constants.

To bound the minimum of \(u\), centre a lifted chart ball there
and rescale by a fixed chart radius to the unit ball.
Put \(v=u+d|z|^2\) for a small fixed \(d>0\).
For every real slope \(\ell\) with \(|\ell|\le d/2\), the value
of \(v-\ell\cdot z\) on the boundary exceeds its value at the
centre. Its minima lie in the interior. The union \(D\) of these
contact points is compact in the ball, and on \(D\) we have
\[
 D^2v\ge0,\qquad |du|\le C d,\qquad u\le\min u+d/2 .
\]
Taking \(d\) small absorbs the quadratic perturbation and the drift
into half the identity, giving
\(B[u]\ge I/2+P(\gamma^{-1}\ddc v)\).
Now \(\det B[u]\le C\) bounds each eigenvalue from above on \(D\).
Taking traces and using \(D^2v\ge0\) bounds the real Hessian there.
The real gradient of \(v\) maps \(D\) onto a set containing the
ball of slopes of radius \(d/2\). The area formula gives a uniform
positive lower bound for the volume of \(D\). Since
\(u\le\min u+d/2\) on \(D\), the \(L^p\) estimate yields
\(\|u\|_\infty\le C\).

\section{A uniform estimate for the complex Hessian}\label{sec:hess}

The logarithm of the density in \eqref{eq:path} can have unbounded
gradient as \(\eps\) decreases. The linearized equation supplies
a weight that controls this derivative. We keep track of the
weight throughout the largest eigenvalue argument of
\cite[Section~3]{STW}.

\begin{lemma}[The complex Hessian bound]\label{lem:hess}
For the smooth solutions of \eqref{eq:path} there is a constant
independent of \(t,\eps\) such that
\begin{equation}\label{eq:estimate}
 \sup_{\OM}|\ddc u|_\gamma\le C K,\qquad
 K=1+\sup_{\OM}|\partial u|_\gamma^2 .
\end{equation}
\end{lemma}
\begin{proof}
We first identify the two estimates for derivatives of \(h\) that
enter the maximum principle. We then compute the terms involving
the drift in Chern covariant derivatives. The last part of the
proof treats separately the two possible ranges of the smallest
eigenvalue of \(A\).

\smallskip
\noindent\textbf{Step 1.} We bound the derivatives of \(h\) with
the weights of the linearized operator. First,
\begin{equation}\label{eq:logbounds}
 h\le C,\qquad \ddc h\ge-C\gamma,\qquad
 e^{h/n}|\partial h|_\gamma\le C .
\end{equation}
The upper bound follows from \eqref{eq:path} and the bound for \(c\).
Since \(r\) is the sum of \(tf\) and a nonnegative constant,
differentiation gives
\(\ddc\log r\ge(tf/r)\ddc\log f\) on \(\{f>0\}\).
The lower bound for \(\ddc h\) extends to the remaining points by
continuity. Nonnegativity of \(r\) and its uniform \(C^2\) bound
give \(|\partial r|\le C\sqrt r\) by Taylor's formula in a direction
of decrease on slightly larger chart balls.
The exponent \(n-1\) in \eqref{eq:path} now gives
\(e^{h/n}|\partial h|\le C r^{-1/n}|\partial r|\le C\).

Write \(\lambda_1\ge\cdots\ge\lambda_n\) for the eigenvalues of
\(A\). Those of \(B\) are
\(\mu_i=(\sum_{j\ne i}\lambda_j)/(n-1)>0\), in increasing order.
In a diagonal unitary frame the linearization has coefficients
\begin{equation}\label{eq:linear}
 F_k=\frac{\partial F}{\partial\lambda_k}
 =\frac{1}{n-1}\sum_{i\ne k}\frac{1}{\mu_i},\qquad
 \FF=\sum_k F_k=\sum_i\frac1{\mu_i},\qquad \sum_k F_k\lambda_k=n .
\end{equation}
Thus \(F_1\le\cdots\le F_n\). For \(k>1\) the sum for \(F_k\)
includes \(1/\mu_1\), giving \(F_k\ge\FF/(n(n-1))\).
Arithmetic--geometric mean and \eqref{eq:logbounds} give
\begin{equation}\label{eq:weight}
 \FF\ge n e^{-h/n}\ge c_*>0,\qquad |\partial h|\le C\FF .
\end{equation}
The positive trace \(\sum_i\lambda_i=\sum_i\mu_i>0\) implies
\(|\lambda_i|\le(n-1)\lambda_1\).
Moreover, \(\lambda_1=\sum_i\mu_i-(n-1)\mu_1\le n\mu_n\).
As \(\lambda_1\) grows, the upper bound for
\(\prod_i\mu_i=e^h\) forces \(\mu_1\) to tend to zero. Hence
\begin{equation}\label{eq:large}
 \FF-n\ge\tfrac12\FF
 \quad\text{for }\lambda_1\ge C .
\end{equation}

\smallskip
\noindent\textbf{Step 2.} We fix the test function and identify
the weights on derivatives of the drift. Take a maximum of
\[
 \log\lambda_1+\varphi(s)+\psi(u),\qquad
 s=|\partial u|^2,\quad
 \varphi(s)=-\tfrac12\log(1-s/(2K)),\quad
 \psi(u)=D_1 e^{-D_2u}.
\]
The positive constants \(D_1,D_2\) will be chosen at the end.
In a lifted chart about the maximum, choose a unitary frame
diagonalizing \(A\) at the point. Write \(\lambda=\lambda_1\)
there. It suffices to consider \(\lambda\ge K\) large enough for
\eqref{eq:large}, since smaller values already satisfy the desired
bound at the maximum.

Lower indices with \(\gamma\), so that
\(g_{i\bar j}=\gamma_{i\bar j}+U_{i\bar j}+W_{i\bar j}\)
and \(U_{i\bar j}=u_{i\bar j}\). A comma denotes Chern covariant
differentiation, with indices read from left to right.
For \(u_p=\partial_p u\) put
\[
 N_k^2=\sum_p|u_{p,k}|^2,\quad M_k^2=\sum_p|U_{p\bar k}|^2,\quad
 D=\sum_k F_k(N_k^2+M_k^2),\quad
 J=\sum_k F_k|u_k|^2 .
\]
We have \(M_k\le C\lambda\) by the eigenvalue bound and
\(|W|\le C\sqrt K\). All calculations below are at this point.
The constants \(C\) are independent of \(D_1,D_2\) until those
parameters are fixed. All estimates are independent of \(t,\eps\).

In any unitary frame
\(Z_{i\bar i}=2\Rea\sum_{p\ne i} a_i^p u_p\)
for smooth complex coefficients. The omitted direction in the
star of \eqref{eq:B} accounts for the absence of \(u_i\)
\cite[(4.3)]{STW}. The coefficient of \(u_i\) vanishes identically
in a unitary frame transported along any curve. Differentiating
this identity gives the same omission for the covariant derivative
of the coefficient tensor. Differentiating the resulting tensor
identity once more gives it for two derivatives as well.

Since \(P\) is parallel, \(P(W)=Z\) gives, for any fixed string
\(\mathcal J\) of at most two derivative indices, including the
empty string,
\begin{equation}\label{eq:transfer}
 \sum_k F_k W_{k\bar k,\mathcal J}=\sum_i\mu_i^{-1} Z_{i\bar i,\mathcal J} .
\end{equation}
The weights are held fixed. A derivative of \(u_p\) on the right
has total coefficient bounded by \(C F_p\), since only the terms
with \(i\ne p\) occur.

\smallskip
\noindent\textbf{Step 3.} We estimate the differentiated drift
and the linearized operator applied to \(s\).
The two commutations we need are
\begin{equation}\label{eq:comm}
 \begin{aligned}
 u_{p,k\bar k}&=U_{k\bar k,p}+O(M_k+\sqrt K),\\
 U_{1\bar1,k\bar k}
 &=U_{k\bar k,1\bar1}
    +O\left(\lambda+\sum_p|U_{1\bar p,k}|\right).
 \end{aligned}
\end{equation}
For the first identity, commute the mixed derivatives on
\(\partial u\), at a cost \(O(\sqrt K)\) from curvature.
Interchanging the holomorphic indices in \(U_{p\bar k,k}\)
adds \(O(M_k)\) from torsion.

For the second identity, interchange \(1,k\) in \(U_{1\bar1,k}\),
differentiate by \(\bar k\), and commute the mixed derivatives on
\(U\). Next interchange \(\bar1,\bar k\) in \(U_{k\bar1,\bar k}\),
differentiate by \(1\), and commute again. Curvature and
differentiated torsion contribute \(O(\lambda)\).
The first derivatives multiplied by torsion are
\(U_{p\bar1,\bar k}\) and \(U_{k\bar p,1}\).
Conjugation for the first and one further interchange for the
second bound them by \(|U_{1\bar p,k}|+C\lambda\).

Differentiating the equation once gives
\(\sum_k F_k g_{k\bar k,p}=h_p\).
In \eqref{eq:transfer} use
\(|u_{k,p}|\le |u_{p,k}|+C\sqrt K\) and
\(|u_{\bar k,p}|=|U_{p\bar k}|\) to obtain
\[
 \left|\sum_k F_k W_{k\bar k,p}\right|
 \le C\left(\sqrt K\FF+\sum_k F_k(N_k+M_k)\right).
\]
Combining this bound with \eqref{eq:weight} and the first line of
\eqref{eq:comm} gives, for every \(p\),
\begin{equation}\label{eq:third}
 \left|\sum_k F_k u_{p,k\bar k}\right|
 \le C\left(\sqrt K\FF+\sum_k F_k(N_k+M_k)\right).
\end{equation}
Differentiating \(s=|\partial u|^2\) now yields
\begin{equation}\label{eq:grad}
 \sum_k F_k s_{k\bar k}\ge\tfrac12 D-CK\FF,\qquad
 |s_k|\le C\sqrt K(N_k+M_k).
\end{equation}
In the second derivative of \(s\) the two squared norms give \(D\).
The mixed third derivatives occur paired with first derivatives.
Estimate them by \eqref{eq:third} and Young's inequality, spending
at most half of \(D\). Commuting the conjugate term costs \(O(K\FF)\).

We need two different contractions of the second derivatives of \(W\).
\begin{align}
 \left|\sum_k F_k W_{1\bar1,k\bar k}\right|
 &\le C\left(\lambda\FF+\sum_k F_k N_k\right),\label{eq:wone}\\
 \left|\sum_k F_k W_{k\bar k,1\bar1}\right|
 &\le C\left(\lambda\FF+
      \sum_k F_k(N_k+|g_{1\bar1,k}|)\right).\label{eq:wtwo}
\end{align}
For \eqref{eq:wone}, expand \(W_{1\bar1}\) by the product rule.
Apply \eqref{eq:third} to each gradient component and its conjugate,
using \(M_k\le C\lambda\).
For \eqref{eq:wtwo}, transfer the derivatives to \(Z\) by
\eqref{eq:transfer}. For each \(p\ne i\) the two derivatives on
\(u_p\) contribute at most \(|U_{1\bar1,p}|+C\lambda\) by
\eqref{eq:comm}. A single derivative costs at most \(N_p+C\lambda\).
Commuting mixed derivatives gives these bounds for the conjugate
terms too. Finally,
\(|U_{1\bar1,p}|\le |g_{1\bar1,p}|+C(N_p+\lambda)\)
and \(\sum_{i\ne p}\mu_i^{-1}=(n-1)F_p\), as required.

\smallskip
\noindent\textbf{Step 4.} We derive the maximum inequality, allowing
the largest eigenvalue to have multiplicity.
Extend the chosen frame by radial parallel transport. Its connection
matrix vanishes at the centre and its second derivatives there are
bounded. In this frame subtract from \(A\) the smooth semipositive
endomorphism with diagonal \(0,d_2,\ldots,d_n\), where
\(0<d_2<\cdots<d_n<1\) are fixed.
The new largest eigenvalue \(\Lambda\) is simple near the centre,
equals \(\lambda\) there and satisfies \(\Lambda\le\lambda_1\).
Replacing \(\lambda_1\) by \(\Lambda\) therefore preserves the local
maximum. This test takes place in the lifted chart and works also
at points with isotropy.

The simple eigenvalue formulas give
\[
 \Lambda_k=g_{1\bar1,k},\qquad
 \Lambda_{k\bar k}\ge g_{1\bar1,k\bar k}
       +\frac{c_1}{\lambda}\sum_{p>1}|g_{1\bar p,k}|^2-C\lambda .
\]
Differentiating the eigenvector equation gives two off-diagonal
squares for each \(p>1\), divided by
\(\lambda-\lambda_p+d_p\le n\lambda+1\).
The first covariant derivatives of the perturbation vanish at the
centre. Passing from frame derivatives to covariant second
derivatives costs at most \(C\lambda\).

Extend \(P\) complex linearly and denote the nonnegative term in
the second derivative of the equation by
\[
 \mathcal C=\sum_{i,j}\frac{|P(g_{,1})_{i\bar j}|^2}{\mu_i\mu_j}.
\]
Twice differentiating the log determinant gives
\(\sum_k F_k g_{k\bar k,1\bar1}=h_{1\bar1}+\mathcal C\).
Here we use only the lower bound \(h_{1\bar1}\ge-C\)
from \eqref{eq:logbounds}.
Substitute \(U=g-\gamma-W\) in the second line of \eqref{eq:comm}
and use \(|W_{1\bar p,k}|\le C(N_k+\lambda)\).
By \eqref{eq:wone} and \eqref{eq:wtwo} the two contractions of the
drift are controlled. Absorbing the terms with \(p>1\) into the
off-diagonal squares gives
\begin{equation}\label{eq:eigen}
 \sum_k F_k\Lambda_{k\bar k}\ge \mathcal C
  -C\left(\lambda\FF+\sum_k F_k(N_k+|g_{1\bar1,k}|)\right).
\end{equation}
Together, \eqref{eq:third} and \eqref{eq:eigen} account for all
derivatives of \(h\) in the calculation.

Set \(d=-\psi'>0\) and \(R_k=g_{1\bar1,k}/\lambda\).
Then \(\psi''=D_2d\), and the first derivative test gives
\begin{equation}\label{eq:r}
 R_k=-\varphi's_k+d u_k,\qquad
 |R_k|\le C(N_k+M_k)/\sqrt K+d|u_k|.
\end{equation}
We also have \((4K)^{-1}\le\varphi'\le(2K)^{-1}\) and
\(\varphi''=2(\varphi')^2\). By \eqref{eq:linear}
and \eqref{eq:transfer},
\[
 \psi'\sum_k F_k U_{k\bar k}\ge d(\FF-n)-C d\sum_k F_k|u_k|.
\]
Apply \(\sum_k F_k\partial_k\partial_{\bar k}\) to the perturbed
test function. Substituting \eqref{eq:grad}, \eqref{eq:eigen}
and \eqref{eq:r} gives, for every sufficiently small \(\nu>0\),
\begin{equation}\label{eq:max}
 \begin{aligned}
 0\ge{}&\frac{\mathcal C}{\lambda}
 -\sum_k F_k|R_k|^2+\varphi''\sum_k F_k|s_k|^2
 +a\,D/K\\
 &+(\psi''-C_\nu d)J+d(\FF-n)-C\FF-\nu d\FF ,
 \end{aligned}
\end{equation}
where \(a>0\) is uniform. Young's inequality absorbs
\(C\sum_k F_k(N_k+M_k)/\sqrt K\) into part of \(D/(8K)\)
at a cost \(C\FF\). For the linear gradient terms we used
\(C d|u_k|\le\nu d+C_\nu d|u_k|^2\).

\smallskip
\noindent\textbf{Step 5.} We absorb the negative squares when
\(\lambda_n\ge-\delta\lambda\), for \(0<\delta<1/4\) to be fixed.
It suffices to treat \(\lambda\ge(1+\sup d)K\) since \(\sup d\)
will be uniformly bounded once \(D_1,D_2\) are fixed.
Separate the indices according to the size of the weight by putting
\(\mathcal I=\{k\mid F_k>\delta^{-1}F_1\}\).
For the complementary set, \eqref{eq:r} gives
\[
 \sum_{k\notin \mathcal I}F_k|R_k|^2
 \le\varphi''\sum_{k\notin \mathcal I}F_k|s_k|^2
       +2d^2\delta^{-1}K F_1 .
\]
If \(k\in\mathcal I\), then \(k>1\) and \(\lambda_k<\lambda\).
Use the identity
\(F_k-F_1=(\lambda-\lambda_k)/((n-1)^2\mu_1\mu_k)\)
in the \((k,\bar1)\) terms of \(\mathcal C\) to obtain
\[
 \frac{\mathcal C}{\lambda}
 \ge\sum_{k\in \mathcal I}\frac{F_k-F_1}{\lambda(\lambda-\lambda_k)}
             |g_{k\bar1,1}|^2
 \ge(1-2\delta)\sum_{k\in \mathcal I}F_k
                  \frac{|g_{k\bar1,1}|^2}{\lambda^2}.
\]

The remaining comparison is between \(g_{k\bar1,1}\) and
\(g_{1\bar1,k}\). It is important that its cost be independent of
\(F_1^{-1}\). Put \(N=(\sum_{p>1}N_p^2)^{1/2}\).
For \(k>1\) the wedge formula \eqref{eq:B} omits the holomorphic
index \(1\) in \(Z_{k\bar1}\), so this component contains no \(u_1\).
Since \(W_{k\bar1}=-(n-1)Z_{k\bar1}\) and
\(|u_{p,1}|\le N_p+C\sqrt K\) for \(p>1\), we have
\(|W_{k\bar1,1}|\le C(N+\lambda)\).
Interchanging the holomorphic derivatives of \(U\) then yields
\[
 \left|\frac{g_{k\bar1,1}}{\lambda}-R_k\right|
 \le C(1+N/\lambda),\qquad k>1 .
\]
In the estimate for \(\mathcal C/\lambda\) we may thus replace the
normalized squares by \(|R_k|^2\). The loss in the lower bound is at most
\(C\sum_{k\in\mathcal I}F_k|R_k|(1+N/\lambda)\).
By \eqref{eq:r}, \(M_k\le C\lambda\) and \(\lambda\ge(1+d)K\),
\[
 |R_k|(1+N/\lambda)
 \le C\left(\frac{M_k+N}{\sqrt K}
       +\frac{N^2}{\lambda\sqrt K}+d|u_k|\right),\quad k>1 .
\]
For \(p>1\) we have \(F_p\ge\FF/(n(n-1))\), hence
\(\FF N^2\le n(n-1)D\). Young's inequality bounds the total cost by
\[
 \tfrac a2 D/K+C\FF+\nu d\FF+C_\nu d J ,
\]
provided \(\lambda/K\) is sufficiently large.
For the fraction of the squares still to be absorbed,
\eqref{eq:r} gives
\[
 2\delta\sum_{k\in\mathcal I}F_k|R_k|^2
 \le\varphi''\sum_{k\in\mathcal I}F_k|s_k|^2+4\delta d^2J .
\]
Combining these bounds with \eqref{eq:max} and \eqref{eq:large}
yields
\begin{equation}\label{eq:end}
 \begin{aligned}
 0\ge{}&\tfrac a2 D/K-2d^2\delta^{-1}K F_1
  +(\psi''-C_\nu d-4\delta d^2)J\\
  &+\big((1/2-2\nu)d-C\big)\FF .
 \end{aligned}
\end{equation}

Fix \(\nu<1/8\) first, then \(D_2>C_\nu+1\).
Since \(u\le0\), we can choose \(D_1\) large enough to make the
coefficient of \(\FF\) positive. The uniform bound on \(u\) now
bounds \(\sup d\), so we can take \(4\delta\sup d<1\).
This makes the coefficient of \(J\) nonnegative as well.
Finally, \(D\ge F_1|U_{1\bar1}|^2\) and
\(|U_{1\bar1}|\ge\lambda-C\sqrt K\).
Substitution in \eqref{eq:end} gives \(\lambda\le CK\).

\smallskip
\noindent\textbf{Step 6.} We finish the estimate when
\(\lambda_n<-\delta\lambda\), keeping all constants fixed.
In this range the last eigenvalue contributes enough to \(D\).
Insert the bound
\(\sum_k F_k|R_k|^2\le\varphi''\sum_k F_k|s_k|^2+2d^2K\FF\)
directly into \eqref{eq:max}. This gives \(D/K\le CK\FF\).
Since \(F_n\ge\FF/n\) and
\(|U_{n\bar n}|\ge\delta\lambda-C\sqrt K\),
we again obtain \(\lambda\le CK\).

Both \(\varphi(s)\) and \(\psi(u)\) have uniformly bounded
oscillation. The estimate at the maximum therefore gives
\(\lambda_1\le CK\) everywhere. The trace bound
\(|\lambda_i|\le(n-1)\lambda_1\) and \(|W|\le C\sqrt K\)
now imply \eqref{eq:estimate}.
\end{proof}

\section{The gradient estimate and the limit equation}\label{sec:limit}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:deg}]
The dependence on \(K\) in Lemma~\ref{lem:hess} is exactly what
is needed at the scale of a large gradient. We show that a sequence
with unbounded gradients would give a bounded nonconstant maximal
\((n-1)\)-plurisubharmonic function on \(\CC^n\).

\smallskip
\noindent\textbf{Step 1.} We construct the rescaled limit.
Suppose that a sequence of smooth solutions along the paths satisfies
\(L_j:=\max|\partial u_j|_\gamma\to\infty\).
By compactness, after passage to a subsequence we may take lifts
\(x_j\) of the maximum points in a single chart, converging to an
interior point \(x\). In linear coordinates with \(\gamma(x)=I\), set
\[
 v_j(z)=u_j(x_j+z/L_j),\qquad
 \gamma_j(z)=\gamma(x_j+z/L_j)
\]
on balls whose radii tend to infinity. Here \(\gamma_j\) denotes
the coefficient matrix. The functions \(v_j\) and their gradients
are uniformly bounded, and \(|\partial v_j(0)|_{\gamma_j}=1\).
The factor \(L_j^{-2}\) in the mixed second derivatives absorbs
the factor \(1+L_j^2\) in Lemma~\ref{lem:hess}.
In particular the Euclidean Laplacians of the \(v_j\) are bounded.
Interior \(W^{2,p}\) estimates for every finite \(p>1\) and compact
embedding give a subsequence converging in \(C^{1,\alpha}_{\loc}\)
for every \(0<\alpha<1\). The limit \(v\) is bounded and Lipschitz
on \(\CC^n\), with \(|\partial v(0)|=1\).

For a metric matrix \(\tau\) write
\(P_\tau(\ddc v)=P(\tau^{-1}\ddc v)\).
Since \(Z\) is linear in the gradient, on compact sets we have
\[
 0<B_j':=L_j^{-2} B[u_j](x_j+z/L_j)
     =P_{\gamma_j}(\ddc v_j)+O(L_j^{-1}),\qquad
 \det B_j'\le C L_j^{-2n}.
\]
Matrix inequalities here use the corresponding metrics.
As \(\gamma_j\to I\) smoothly on compact sets, the first inequality
passes to \(P_I(\ddc v)\ge0\) in distributions. This is
\((n-1)\)-plurisubharmonicity in the sense of
\cite[Section~5]{TW}.

\smallskip
\noindent\textbf{Step 2.} We use the determinant bound to prove
maximality. Suppose that a continuous \((n-1)\)-plurisubharmonic
function on a neighbourhood of the closure of a bounded domain
\(D\) is at most \(v\) on \(\partial D\) and exceeds \(v\) at
an interior point. Add a small positive multiple of
\(|z|^2-R^2\) with \(R>\sup_{\bar D}|z|\), keeping the strict
inequality at that point. The boundary inequality is now strict.
Convolve on a slightly smaller neighbourhood of \(\bar D\).
The constant coefficient operator \(P_I\ddc\) commutes with
convolution. For sufficiently small smoothing radius this gives
a smooth function \(w\) with \(P_I(\ddc w)\ge dI\) for some \(d>0\),
\(w<v\) on \(\partial D\), and \(w>v\) somewhere in \(D\).

For large \(j\) the maximum of \(w-v_j\) lies in the interior.
There \(\ddc v_j\ge\ddc w\).
Positivity of \(P\) on nonnegative matrices, convergence of the
metrics and the vanishing rescaling error give \(B_j'\ge(d/2)I\).
This contradicts \(\det B_j'\le CL_j^{-2n}\).
The limit \(v\) is therefore maximal. The Liouville theorem of
Tosatti and Weinkove \cite[Theorem~5.2]{TW} forces \(v\) to be
constant, contradicting \(|\partial v(0)|=1\).
We have proved the uniform gradient bound. Lemma~\ref{lem:hess}
then bounds \(\ddc u\) uniformly as well.

\smallskip
\noindent\textbf{Step 3.} We establish higher regularity wherever
\(r\) has a uniform positive lower bound.
On smaller chart balls the Euclidean Laplace estimates first give
uniform \(C^{1,\alpha}\) bounds for each \(0<\alpha<1\).
Where \(r\) is bounded below, the uniform upper bound on \(B[u]\)
and its determinant equation keep all eigenvalues in a compact
subinterval of \((0,\infty)\).

We check the hypotheses of the local \(C^{2,\alpha'}\) estimate
in \cite[Theorem~1.2 and the discussion of (1.6)]{TWWY}.
In a smooth unitary frame, \(I+Z(du)\) is a uniformly Hölder
matrix field. The linear map on real Hessians first takes the
complex Hessian, changes to this frame, and applies \(P\).
It preserves nonnegativity. On the nonnegative cone the trace
of the image is comparable to the real trace, which gives the
required norm bounds. Realifying Hermitian matrices turns the
operator into \(\tfrac12\log\det_{\RR}\). It is concave and
uniformly elliptic on the compact convex set of real symmetric
matrices satisfying the indicated eigenvalue bounds.
The right hand side has uniform local Hölder bounds.
The estimate therefore applies for some \(\alpha'>0\).
Differentiating and using interior Schauder estimates gives bounds
for all higher derivatives on smaller balls.

\smallskip
\noindent\textbf{Step 4.} We close the path and let the regularization
parameter tend to zero. For fixed \(\eps\) the lower bound for \(r\)
holds everywhere and is uniform in \(t\). Compactness now gives
closedness of the path, hence a solution at \(t=1\).

Let \(\eps\downarrow0\). After passage to a subsequence we have
\(c_\eps\to c>0\) and \(u_\eps\to u\) in \(C^{1,\alpha}\) for
every \(0<\alpha<1\). The mixed complex second derivatives converge
weakly star in \(L^\infty\) in the charts.
Thus \eqref{eq:ansatz} holds distributionally on the entire
orbifold and \(\Psi_u\) is a positive current with locally bounded
coefficients. On compact subsets of \(\{f>0\}\) the convergence
is smooth. There the determinant stays positive, so \(\Psi_u\)
is strictly positive and satisfies \eqref{eq:deg}.
\end{proof}

\Needspace{10\baselineskip}
\section{Descent and the discrepancy criterion}\label{sec:descent}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:extend} and the identity
\(\pi_*T=\widetilde{\beta^{n-1}}\) give the extension assertion.
For existence we descend the solution of Proposition~\ref{prop:deg}.
For necessity we first determine the volume of any solution and
then test its mass near a general point of each exceptional divisor.

\smallskip
\noindent\textbf{Step 1.} Assume that \(X\) is klt. We construct
the metric and identify its extended class.
Take \(\OY,\Pi,\gamma\) from Section~\ref{sec:roots} and apply
Proposition~\ref{prop:deg} with \(f=\Pi^*\mu_h/\gamma^n\).
The identification of \(\OY\setminus\mathcal E\) with \(X^\circ\)
transports \(\Psi_u^{1/(n-1)}\) to a metric \(\alpha\).
By \eqref{eq:deg}, \(\alpha^n=c\mu_h\) and hence
\(\Ric(\alpha)=\eta|_{X^\circ}\).

The coefficients of \(\Psi_u\) are bounded in orbifold charts,
so this current gives no mass to \(\mathcal E\).
A smooth test form on \(X\) pulls back to a smooth form in each
chart. Testing against \(\omega\) gives finite mass downstairs.
Integration over the complement of \(\mathcal E\) and
\eqref{eq:ansatz} give
\[
 \widetilde{\alpha^{n-1}}=\Pi_*\Psi_u
 =\Pi_*\gamma^{n-1}
     +\Rea\bpa\,\Pi_*(-\ii\partial u\wedge\gamma^{n-2}) .
\]
This identity proves \(\ddc\)-closedness of the trivial extension.
Proposition~\ref{lem:rootlift} identifies its Aeppli class with the
prescribed one. In this way the descent avoids taking any product
of singular currents on \(X\).

\smallskip
\noindent\textbf{Step 2.} Conversely, we prove that any solution
has volume proportional to \(\mu_h\).
Suppose that \(\alpha\) has the stated finite mass and satisfies
\eqref{eq:goal}. The klt condition is automatic for smooth \(X\),
so we may assume that \(X\) is singular. On \(Y\setminus E\) set
\[
 w=\log\frac{(\pi^*\alpha)^n}{\pi^*\mu_h},\qquad
 R=(\pi^*\alpha)^{n-1},\qquad p=\frac{n-1}{n}.
\]
The Ricci equation makes \(w\) pluriharmonic there.
Lemma~\ref{lem:extend} gives finite integrals of both \(R\wedge\tau\)
and \(R\wedge B\) over \(Y\setminus E\), with \(B\) as in
\eqref{eq:cusp}. We use the first integral to control the growth
of \(w\) and reserve the second for the discrepancy bound.

In the coordinates of \eqref{eq:density}, the function
\(z=w+\sum_i a_i\log|s_i|^2\) is pluriharmonic off \(E\).
On a relatively compact polydisc the arithmetic--geometric mean
inequality for \(\tau\) relative to \(\pi^*\alpha\) gives
\[
 R\wedge\tau\ge
 \left(\frac{(\pi^*\alpha)^n}{dV_s}\right)^p
 \left(\frac{\tau^n}{dV_s}\right)^{1/n}dV_s
 \ge c_1 e^{p z}\,dV_s .
\]
Thus \(e^{p z}\) is integrable and is plurisubharmonic off \(E\).
Pass to a smaller polydisc with \(|s_i|<1\).
For \(c_2>0\) sufficiently small, the ball centred at \(s\) of
radius \(c_2\min_{i\le r}|s_i|\) stays inside the original
polydisc and misses \(E\). The submean inequality gives
\[
 e^{p z(s)}\le C\big(\min_{i\le r}|s_i|\big)^{-2n}.
\]
Consequently \(w+L\sum_{i=1}^r\log|s_i|^2\) is locally bounded
above for \(L>n/p+\max_i|a_i|\).
This argument also applies over a centre of codimension two.

The removable singularities theorem extends the corrected
function plurisubharmonically across \(E\).
Equivalently, add \(\epsilon\sum_i\log|s_i|^2\), extend by
\(-\infty\), and take the upper regularization of the increasing
limit as \(\epsilon\downarrow0\).
It follows that \(w\) is locally integrable. Its local extensions
agree almost everywhere since they agree off \(E\), so \(w\)
defines a global distribution on \(Y\).
Locally \(\ddc w\) is a difference of positive currents.
It is therefore an order-zero current supported on \(E\), and it
is globally \(\ddc\)-exact. Lemma~\ref{lem:exceptional} forces
\(\ddc w=0\). By elliptic regularity and compactness \(w\) is
constant, which gives \(\alpha^n=c\mu_h\).

\Needspace{16\baselineskip}
\smallskip
\noindent\textbf{Step 3.} We prove the strict inequality \(a_i>-1\)
using the weighted mass in \eqref{eq:cusp}.
Choose a general point of \(E_i\) and a polydisc about it meeting
no other component. Write \(E_i=\{s=0\}\),
\(\ell=\log(1/|s|)\), and let \(dV\) be coordinate volume.
By \eqref{eq:log}, \(H_s=b_i/s+O(1)\).
Wedge the rank-one term in the lower bound for \(B\) in the proof
of Lemma~\ref{lem:extend} with \(\tau^{n-1}\).
For the volume of \(\pi^*\alpha\), use the constancy of \(w\)
and \eqref{eq:density}. The resulting bounds are
\[
 B^n\ge\frac{c_1}{|s|^2 \ell^2}\,dV,\qquad
 (\pi^*\alpha)^n\ge c_2 |s|^{2a_i}\,dV .
\]
Applying the arithmetic--geometric mean inequality to \(B\)
relative to \(\pi^*\alpha\) gives
\[
 R\wedge B\ge
 c_3 |s|^{(2(n-1)a_i-2)/n} \ell^{-2/n}\,dV .
\]
If \(a_i\le-1\), the exponent of \(|s|\) is at most \(-2\).
Even at equality the integral in the normal direction diverges,
since
\[
 \int_0^{r_0}\frac{dr}{r(\log(1/r))^{2/n}}=\infty .
\]
This contradicts the finiteness of \(\int_{Y\setminus E}R\wedge B\).
It follows that \(a_i>-1\) for every \(i\), so \(X\) is klt.
\end{proof}

\renewcommand{\bibliofont}{\footnotesize\raggedright}

\end{document}